\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{18,70,92}
\definecolor{accent}{RGB}{151,57,19}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Conformal components and real preimage lengths for a divisor kernel at twin-prime centres},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}

\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\LL}{\mathcal L}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\meas}{\operatorname{meas}}
\dedicatory{\upshape This is the twenty-sixth paper in the series \emph{Complex Geometry of Integers}.}
\title[Conformal components of a divisor kernel]{Conformal components and real preimage lengths\\ for a divisor kernel at twin-prime centres}
\subjclass[2020]{Primary 30D30, 11A25. Secondary 30C20, 11N05, 28A75}
\keywords{Cauchy transform, univalent function, divisor function, twin primes, preimage length, spherical area}
\begin{document}
\begin{abstract}
We construct a meromorphic function whose inverse image of the lower
half-plane in the upper half-plane has one component at each signed
twin-prime centre of absolute value at least six. Each component maps
conformally onto the entire lower half-plane. A comparison with the
cosecant gives a sharp separation threshold for general lattice
weights. For a related family of real meromorphic maps we compute
the excess length of the inverse image of a fixed interval. Its
derivative jumps are positive weighted sums over level sets of the
residues. For the divisor weights the first jump detects twin primes
beyond a cutoff. A short-interval theorem of Wu gives a lower bound
for the sum of the first two jumps. The estimate leaves open the
positivity of the first jump at arbitrarily large cutoffs.
\end{abstract}
\maketitle

\section{Two inverse problems for a divisor kernel}

\noindent\textbf{Two centres.}
The neighbours of $6$ are the primes $5$ and $7$. The neighbours
of $8$ are $7$ and $9=3^2$. In the family $\Psi_t$ of
Section~\ref{weights}, the residues at these centres are $t$ and
$t-2$, respectively. For $2<t\le9/4$ the set $\{\im z>0,\ \im\Psi_t(z)<0\}$
has one component near each centre. Each maps conformally onto
the lower half-plane.
As $t$ decreases to $2$, the component at $8$ shrinks to the real
axis and disappears. The one at $6$ persists
(Figure~\ref{fig:centres}). Theorem~\ref{strip} gives the separation
criterion and Proposition~\ref{escape} quantifies the collapse.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=144pt,y=144pt,font=\footnotesize]
\node[anchor=east] at (-.410,.16) {$m=6$};
\node[anchor=east] at (-.410,-.33) {$m=8$};

\node at (0.00,.443) {$t=9/4$};
\begin{scope}[shift={(0.00,0.00)}]
\path[fill=ink!21,draw=ink,line width=.76pt,line join=round]
(0.274012,0.000000) -- (0.273815,0.011955) -- (0.273225,0.023904) -- (0.272239,0.035841) -- (0.270855,0.047759) -- (0.269070,0.059651)
 -- (0.266878,0.071510) -- (0.264274,0.083325) -- (0.261253,0.095088) -- (0.257807,0.106787) -- (0.253928,0.118409) -- (0.249611,0.129939)
 -- (0.244845,0.141361) -- (0.239624,0.152657) -- (0.233941,0.163807) -- (0.227788,0.174788) -- (0.221160,0.185575) -- (0.214051,0.196142)
 -- (0.206460,0.206460) -- (0.198384,0.216498) -- (0.189825,0.226224) -- (0.180785,0.235604) -- (0.171272,0.244601) -- (0.161294,0.253181)
 -- (0.150865,0.261305) -- (0.140000,0.268938) -- (0.128721,0.276042) -- (0.117050,0.282583) -- (0.105015,0.288526) -- (0.092647,0.293839)
 -- (0.079981,0.298492) -- (0.067054,0.302461) -- (0.053907,0.305720) -- (0.040582,0.308252) -- (0.027125,0.310042) -- (0.013582,0.311080)
 -- (0.000000,0.311360) -- (-0.013573,0.310880) -- (-0.027091,0.309646) -- (-0.040505,0.307666) -- (-0.053771,0.304953) -- (-0.066846,0.301524)
 -- (-0.079688,0.297400) -- (-0.092258,0.292606) -- (-0.104521,0.287170) -- (-0.116445,0.281123) -- (-0.128000,0.274496) -- (-0.139161,0.267325)
 -- (-0.149906,0.259644) -- (-0.160216,0.251490) -- (-0.170078,0.242897) -- (-0.179480,0.233903) -- (-0.188413,0.224542) -- (-0.196872,0.214848)
 -- (-0.204853,0.204853) -- (-0.212357,0.194590) -- (-0.219386,0.184086) -- (-0.225941,0.173371) -- (-0.232028,0.162468) -- (-0.237653,0.151402)
 -- (-0.242821,0.140193) -- (-0.247541,0.128862) -- (-0.251819,0.117425) -- (-0.255663,0.105899) -- (-0.259079,0.094297) -- (-0.262076,0.082632)
 -- (-0.264658,0.070915) -- (-0.266833,0.059156) -- (-0.268606,0.047362) -- (-0.269979,0.035543) -- (-0.270958,0.023706) -- (-0.271544,0.011856)
 -- (-0.271740,0.000000)
;
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\fill[ink] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$6$};
\end{scope}
\begin{scope}[shift={(0.00,-0.49)}]
\path[fill=accent!21,draw=accent,line width=.76pt,line join=round]
(0.102140,0.000000) -- (0.102046,0.004455) -- (0.101765,0.008903) -- (0.101297,0.013336) -- (0.100642,0.017746) -- (0.099802,0.022126)
 -- (0.098778,0.026467) -- (0.097570,0.030764) -- (0.096181,0.035007) -- (0.094613,0.039190) -- (0.092867,0.043304) -- (0.090946,0.047343)
 -- (0.088853,0.051299) -- (0.086591,0.055164) -- (0.084163,0.058932) -- (0.081573,0.062593) -- (0.078826,0.066143) -- (0.075925,0.069572)
 -- (0.072875,0.072875) -- (0.069682,0.076044) -- (0.066350,0.079073) -- (0.062886,0.081955) -- (0.059296,0.084684) -- (0.055586,0.087253)
 -- (0.051764,0.089657) -- (0.047836,0.091891) -- (0.043809,0.093949) -- (0.039693,0.095826) -- (0.035494,0.097518) -- (0.031221,0.099021)
 -- (0.026884,0.100331) -- (0.022490,0.101445) -- (0.018049,0.102360) -- (0.013570,0.103074) -- (0.009062,0.103585) -- (0.004536,0.103891)
 -- (0.000000,0.103993) -- (-0.004536,0.103890) -- (-0.009062,0.103581) -- (-0.013569,0.103069) -- (-0.018048,0.102353) -- (-0.022488,0.101437)
 -- (-0.026881,0.100322) -- (-0.031218,0.099010) -- (-0.035489,0.097506) -- (-0.039687,0.095813) -- (-0.043802,0.093935) -- (-0.047828,0.091876)
 -- (-0.051754,0.089641) -- (-0.055576,0.087236) -- (-0.059284,0.084666) -- (-0.062873,0.081937) -- (-0.066335,0.079055) -- (-0.069665,0.076026)
 -- (-0.072857,0.072857) -- (-0.075906,0.069555) -- (-0.078805,0.066125) -- (-0.081551,0.062576) -- (-0.084140,0.058915) -- (-0.086566,0.055149)
 -- (-0.088827,0.051284) -- (-0.090919,0.047329) -- (-0.092839,0.043291) -- (-0.094584,0.039178) -- (-0.096151,0.034996) -- (-0.097540,0.030754)
 -- (-0.098747,0.026459) -- (-0.099771,0.022119) -- (-0.100610,0.017740) -- (-0.101264,0.013332) -- (-0.101732,0.008900) -- (-0.102013,0.004454)
 -- (-0.102107,0.000000)
;
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\fill[accent] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$8$};
\end{scope}
\node at (0.85,.443) {$t=33/16$};
\begin{scope}[shift={(0.85,0.00)}]
\path[fill=ink!21,draw=ink,line width=.76pt,line join=round]
(0.263536,0.000000) -- (0.263342,0.011498) -- (0.262759,0.022988) -- (0.261787,0.034465) -- (0.260422,0.045919) -- (0.258661,0.057344)
 -- (0.256502,0.068729) -- (0.253939,0.080067) -- (0.250967,0.091345) -- (0.247581,0.102551) -- (0.243775,0.113674) -- (0.239542,0.124698)
 -- (0.234876,0.135606) -- (0.229773,0.146381) -- (0.224224,0.157004) -- (0.218227,0.167452) -- (0.211777,0.177702) -- (0.204870,0.187729)
 -- (0.197507,0.197507) -- (0.189686,0.207006) -- (0.181411,0.216197) -- (0.172686,0.225049) -- (0.163519,0.233530) -- (0.153920,0.241606)
 -- (0.143901,0.249244) -- (0.133479,0.256412) -- (0.122674,0.263076) -- (0.111509,0.269206) -- (0.100008,0.274770) -- (0.088202,0.279741)
 -- (0.076122,0.284093) -- (0.063804,0.287802) -- (0.051284,0.290847) -- (0.038602,0.293213) -- (0.025799,0.294887) -- (0.012917,0.295858)
 -- (0.000000,0.296123) -- (-0.012910,0.295681) -- (-0.025768,0.294534) -- (-0.038534,0.292691) -- (-0.051164,0.290163) -- (-0.063619,0.286965)
 -- (-0.075861,0.283116) -- (-0.087854,0.278638) -- (-0.099566,0.273555) -- (-0.110966,0.267895) -- (-0.122026,0.261685) -- (-0.132722,0.254958)
 -- (-0.143034,0.247743) -- (-0.152944,0.240074) -- (-0.162436,0.231983) -- (-0.171499,0.223501) -- (-0.180123,0.214662) -- (-0.188302,0.205496)
 -- (-0.196033,0.196033) -- (-0.203312,0.186301) -- (-0.210141,0.176329) -- (-0.216520,0.166141) -- (-0.222452,0.155763) -- (-0.227941,0.145215)
 -- (-0.232993,0.134518) -- (-0.237611,0.123693) -- (-0.241803,0.112755) -- (-0.245573,0.101720) -- (-0.248928,0.090603) -- (-0.251874,0.079415)
 -- (-0.254414,0.068170) -- (-0.256555,0.056877) -- (-0.258301,0.045545) -- (-0.259655,0.034184) -- (-0.260620,0.022801) -- (-0.261198,0.011404)
 -- (-0.261391,0.000000)
;
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\fill[ink] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$6$};
\end{scope}
\begin{scope}[shift={(0.85,-0.49)}]
\path[fill=accent!21,draw=accent,line width=.76pt,line join=round]
(0.051416,0.000000) -- (0.051367,0.002243) -- (0.051222,0.004481) -- (0.050980,0.006712) -- (0.050642,0.008929) -- (0.050208,0.011131)
 -- (0.049679,0.013311) -- (0.049056,0.015467) -- (0.048340,0.017594) -- (0.047533,0.019689) -- (0.046636,0.021747) -- (0.045650,0.023764)
 -- (0.044577,0.025737) -- (0.043420,0.027661) -- (0.042180,0.029534) -- (0.040859,0.031352) -- (0.039460,0.033111) -- (0.037985,0.034807)
 -- (0.036438,0.036438) -- (0.034821,0.038000) -- (0.033137,0.039491) -- (0.031388,0.040906) -- (0.029580,0.042244) -- (0.027714,0.043502)
 -- (0.025794,0.044677) -- (0.023825,0.045767) -- (0.021809,0.046770) -- (0.019751,0.047684) -- (0.017655,0.048506) -- (0.015524,0.049236)
 -- (0.013363,0.049871) -- (0.011176,0.050411) -- (0.008967,0.050854) -- (0.006741,0.051200) -- (0.004501,0.051447) -- (0.002253,0.051596)
 -- (0.000000,0.051645) -- (-0.002253,0.051595) -- (-0.004501,0.051447) -- (-0.006740,0.051199) -- (-0.008967,0.050853) -- (-0.011175,0.050409)
 -- (-0.013362,0.049869) -- (-0.015523,0.049233) -- (-0.017654,0.048503) -- (-0.019750,0.047681) -- (-0.021808,0.046767) -- (-0.023823,0.045764)
 -- (-0.025792,0.044673) -- (-0.027711,0.043498) -- (-0.029577,0.042240) -- (-0.031385,0.040902) -- (-0.033133,0.039486) -- (-0.034817,0.037996)
 -- (-0.036434,0.036434) -- (-0.037980,0.034803) -- (-0.039455,0.033106) -- (-0.040853,0.031348) -- (-0.042174,0.029530) -- (-0.043413,0.027657)
 -- (-0.044571,0.025733) -- (-0.045643,0.023760) -- (-0.046629,0.021743) -- (-0.047526,0.019686) -- (-0.048333,0.017592) -- (-0.049048,0.015465)
 -- (-0.049671,0.013309) -- (-0.050199,0.011129) -- (-0.050633,0.008928) -- (-0.050971,0.006710) -- (-0.051213,0.004481) -- (-0.051359,0.002242)
 -- (-0.051407,0.000000)
;
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\fill[accent] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$8$};
\end{scope}
\node at (1.70,.443) {$t=2$};
\begin{scope}[shift={(1.70,0.00)}]
\path[fill=ink!21,draw=ink,line width=.76pt,line join=round]
(0.259906,0.000000) -- (0.259713,0.011339) -- (0.259134,0.022671) -- (0.258166,0.033988) -- (0.256809,0.045282) -- (0.255058,0.056545)
 -- (0.252912,0.067767) -- (0.250365,0.078940) -- (0.247412,0.090051) -- (0.244049,0.101088) -- (0.240270,0.112040) -- (0.236069,0.122890)
 -- (0.231441,0.133623) -- (0.226381,0.144220) -- (0.220882,0.154663) -- (0.214941,0.164930) -- (0.208555,0.174999) -- (0.201722,0.184844)
 -- (0.194439,0.194439) -- (0.186709,0.203757) -- (0.178534,0.212769) -- (0.169920,0.221444) -- (0.160874,0.229751) -- (0.151406,0.237659)
 -- (0.141529,0.245136) -- (0.131260,0.252149) -- (0.120618,0.258667) -- (0.109626,0.264660) -- (0.098308,0.270099) -- (0.086694,0.274957)
 -- (0.074814,0.279208) -- (0.062702,0.282831) -- (0.050395,0.285806) -- (0.037931,0.288118) -- (0.025350,0.289752) -- (0.012692,0.290702)
 -- (0.000000,0.290962) -- (-0.012685,0.290532) -- (-0.025320,0.289414) -- (-0.037865,0.287616) -- (-0.050279,0.285149) -- (-0.062524,0.282028)
 -- (-0.074562,0.278270) -- (-0.086359,0.273896) -- (-0.097882,0.268930) -- (-0.109103,0.263397) -- (-0.119993,0.257326) -- (-0.130530,0.250746)
 -- (-0.140693,0.243687) -- (-0.150463,0.236180) -- (-0.159826,0.228256) -- (-0.168771,0.219946) -- (-0.177287,0.211282) -- (-0.185368,0.202294)
 -- (-0.193009,0.193009) -- (-0.200209,0.183458) -- (-0.206966,0.173665) -- (-0.213281,0.163656) -- (-0.219157,0.153455) -- (-0.224597,0.143084)
 -- (-0.229605,0.132563) -- (-0.234186,0.121910) -- (-0.238346,0.111142) -- (-0.242088,0.100276) -- (-0.245420,0.089325) -- (-0.248345,0.078303)
 -- (-0.250870,0.067220) -- (-0.252998,0.056088) -- (-0.254733,0.044916) -- (-0.256079,0.033713) -- (-0.257039,0.022488) -- (-0.257614,0.011248)
 -- (-0.257805,0.000000)
;
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\fill[ink] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$6$};
\end{scope}
\begin{scope}[shift={(1.70,-0.49)}]
\node[text=black!75] at (0,.122) {\itshape no component};
\draw[black!62,line width=.36pt] (-.366,0) -- (.366,0);
\draw[black!42,densely dotted] (0,0) -- (0,.345);
\draw[black!62] (-.25,0) -- (-.25,-.018) (.25,0) -- (.25,-.018);
\draw[black!66,fill=white] (0,0) circle[radius=1.47pt];
\node[below=3.5pt,inner sep=1pt] at (0,0) {$8$};
\end{scope}
\end{tikzpicture}
\caption{The shaded regions show numerical approximations to
$\im\Psi_t(z)<0$ in the upper half-plane near $6$ and $8$.
All panels use the same scale. The ticks mark $m\pm1/4$.
At $t=2$ the pole at $8$ becomes removable.}
\label{fig:centres}
\end{figure}

\noindent
\textbf{The uncorrected kernel.}
Let $\HH^\pm=\{z:\pm\im z>0\}$. For a real sequence $v$ with
$v_{-n}=v_n$ and $\sum_n|v_n|/(1+n^2)<\infty$ write
\begin{equation}\label{Cauchy}
 \mathcal C[v](z)=\frac{v_0}{z}+
 \sum_{n\ge1}v_n\left(\frac1{z-n}+\frac1{z+n}\right).
\end{equation}
The paired series converges normally off the integers. We fill
all removable singularities. Write $\tau(a)$ for the number of
positive divisors of $a\ge1$. Put
\[
 \beta(n)=
 \begin{cases}\tau(|n|)-2,&|n|\ge2,\\0,&|n|\le1,\end{cases}
 \quad S_n=\beta(n-1)+\beta(n+1),\qquad D=\mathcal C[S].
\]
The function $D$ is the sum of the two translates
$\mathcal C[\beta](z-1)+\mathcal C[\beta](z+1)$. Shifting the
symmetric truncations changes the endpoint terms by $O(n^{-1/2})$.
Define
\[
 \mathcal T=\{m\in\Z:m\ge6,\ m-1\text{ and }m+1\text{ are prime}\}.
\]
For $m\ge6$, the condition $S_m=0$ is equivalent to $m\in\mathcal T$.
Every such $m$ is a multiple of six, by reduction modulo two and three.
The pair $(3,5)$ is excluded throughout.

\begin{theorem}\label{intro}
For
\[
 \Phi(z)=\frac{\pi}{6}\cot\frac{\pi z}{6}-\frac1z-D(z)
\]
the components of $\{z\in\HH^+:\im\Phi(z)<0\}$ are indexed by
$m\in\mathcal T\cup(-\mathcal T)$. Each component lies in
$|z-m|<1/2$, has $m$ as a boundary pole, and maps conformally
onto $\HH^-$. Hence for every $w\in\HH^-$ the solutions of
$\Phi(z)=w$ in $\HH^+$ are simple, one in each component.
\end{theorem}

Let $U=\{z\in\HH^+:\re z>0,\ \im\Phi(z)<0\}$. With $\dd A$
denoting Euclidean area, the change of variables on each component
gives the identity
\begin{equation}\label{area}
 \frac{2}{\pi}\int_U
       \frac{|\Phi'(z)|^2}{(1+|\Phi(z)|^2)^2}\,\dd A(z)
       =\#\mathcal T .
\end{equation}
Indeed, the integral of $(1+|w|^2)^{-2}$ over $\HH^-$ is $\pi/2$.
The identity allows infinity. Restricting the real part to
$0<\re z<X+1/2$ counts exactly the centres through any integer $X\ge1$.

The second inverse problem is on the real axis. Put
\[
 C_N(z)=\sum_{\substack{m>N\\6\mid m}}
             \left(\frac1{z-m}+\frac1{z+m}\right),\qquad
 F(z)=z-D(z),\qquad E=\{x\in\R:|F(x)|\le1\}.
\]
Here and below $N$ is a positive integer and we omit poles from
real preimages. The set $E$ is independent of $N$.

\begin{theorem}\label{linearintro}
One has $\meas E=2$. For all sufficiently large $N$ the integral
below converges absolutely and satisfies
\begin{equation}\label{fixed}
 -\int_E\left(\frac{C_N(x)}{1-D'(x)}\right)'\dd x
  =4\sum_{\substack{m\in\mathcal T\\m>N}}
               \frac{1}{(m-D(m))^2-1}.
\end{equation}
It equals the right derivative at zero of
$\frac12\meas\{x:|F(x)+t C_N(x)|\le1\}$, whose left derivative is zero.
\end{theorem}

Each summand on the right, including its factor four, is positive
and asymptotic to $4/m^2$. Thus \eqref{fixed} tests for a centre
beyond $N$ using the same integration set at every cutoff.
Section~\ref{jumps} gives a general formula for the jumps in
the derivative of the preimage length, and Section~\ref{chen}
applies it to a second choice of residues. The unconditional
lower bound there combines two different arithmetic levels.

\subsection*{Related work}
The pole discrepancy in \cite{poles} counts twin primes by comparing
the supports of two translates. The interpolation series in
\cite{zeros} concerns the distribution of conjugate pairs of zeros.
Here we count inverse images of a fixed nonreal value and study the
lengths of real inverse branches.

For a finite number $\kappa$ of positive residues the total count
with multiplicities has a classical interpretation. Indeed, for a
function $G$ of the form \eqref{Cauchy} with precisely $\kappa$ such
residues, the kernel
\[
 \frac{G(z)-\overline{G(\zeta)}}{z-\overline\zeta}
 =-\sum_n\frac{v_n}{(z-n)(\overline\zeta-n)}
\]
has $\kappa$ negative squares. The upper bound follows from the
sum. To attain it take one point $n+\ii y$ at each positive
residue, multiply the matrix by $y^2$, and let $y\downarrow0$.
For $w\in\HH^-$ the transform $(G-\overline w)/(G-w)$,
after a Cayley change of the independent variable, has the same
negative index for its Schur kernel. This follows by subtracting
the product of the transformed values from one and cancelling the
denominators by diagonal congruence. The Kre\u{\i}n--Langer
factorization \cite[Theorem~4.5]{alpay} gives $\kappa$ poles
counted with multiplicity. The localisation below separates the
individual solutions, proves simplicity and applies to infinitely
many positive residues.

For upper half-plane inner functions normalized at infinity,
invariance of Lebesgue measure is classical
\cite[pp.~233--234]{aaronson}. The residue calculation in
Section~\ref{jumps} recovers the invariant case and evaluates
the additional length from branches with negative derivative.

\section{The components over the lower half-plane}\label{geometry}

\begin{lemma}\label{proper}
Let $G$ be meromorphic on $\C$, real on the real axis at regular
points, with only real simple poles. Suppose that a bounded
horizontal range $a<\re z<b$ has $\im G\ge0$ on both vertical
sides in $\HH^+$, and
\[
 \liminf_{y\to\infty}\ \inf_{a\le x\le b}\im G(x+\ii y)\ge0.
\]
Suppose there are no poles at $a,b$, and at most one pole with
positive residue in $(a,b)$. In this strip the set
$\{\im z>0,\ \im G(z)<0\}$ is empty if there is no such pole.
Otherwise it has one component and $G$ maps it conformally onto
$\HH^-$.
\end{lemma}
\begin{proof}
On any component the map to $\HH^-$ is proper. A sequence mapping
into a compact subset has bounded height, cannot approach a pole
and cannot approach the remaining boundary, where the imaginary
part is nonnegative. Thus the image is open and closed in $\HH^-$.
The number of inverse images counted with multiplicity is locally
constant by the argument principle and properness.

As $Y\to\infty$, a solution of $G(z)=-\ii Y$ must approach a pole
$p$ in the strip. Near a pole of residue $a_p$ the function $1/G$
has a simple zero and the unique local solution is
$p+\ii a_p/Y+O(Y^{-2})$. Only positive residues give solutions in
$\HH^+$. This proves existence in the positive case and leaves room
for just one component of degree one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro}]
Set $L=6\Z\setminus\{0\}$. The partial fractions of the cotangent give
\[
 \frac{\im\Phi(z)}{\im z}
 =\sum_n\frac{S_n-\ind_L(n)}{|z-n|^2}.
\]
For $m\in L$, each of $S_{m-1},S_{m+1}$ is at least three, since
$\beta(m)\ge2$ and $|m\pm2|$ is even and at least four.
These pairs are disjoint. For $r=|z-m|$ their contribution is at least
\[
 3\left(|z-m-1|^{-2}+|z-m+1|^{-2}\right)\ge\frac6{1+r^2}.
\]
For $r\ge1/2$ this exceeds $1/r^2$. Hence the imaginary part is
positive outside the open half-discs of radius $1/2$. In one such
disc all other pairs still dominate their negative terms, so a
negative value requires $S_m=0$. In that case $m$ is a simple pole
of residue one. Apply Lemma~\ref{proper} on the strip
$|\re z-m|<1/2$.
\end{proof}

\begin{theorem}[Separation on alternating lattice sites]\label{strip}
Let $v$ satisfy the assumptions of \eqref{Cauchy} with $v_n\ge0$
and $v_n\ge b>0$ at all odd integers. For $0<t\le b$ put
\[
 G_t(z)=t\frac{\pi}{2}\cot\frac{\pi z}{2}-\mathcal C[v](z).
\]
The inverse image of $\HH^-$ in $\HH^+$ lies in the strips
$|\re z-m|<1/2$ with $m$ even and $v_m<t$. It has exactly one
component in each such strip, mapped conformally onto $\HH^-$.
For $t<b$, every point $x+\ii y$ in the inverse image satisfies
\begin{equation}\label{height}
 \cosh(\pi y)<\frac{b+t}{b-t}\cos(\pi x).
\end{equation}
The upper endpoint $b$ is sharp for this class of weights.
\end{theorem}
\begin{proof}
The paired sum over odd integers is $-(\pi/2)\tan(\pi z/2)$.
Consequently
\[
 G_t(z)=t\pi\csc(\pi z)-\mathcal C[v-t\ind_{2\Z+1}](z).
\]
The subtracted transform has nonpositive imaginary part. Since
\[
 \im(\pi\csc(\pi z))=
 \frac{-\pi\cos(\pi x)\sinh(\pi y)}
 {\sin^2(\pi x)+\sinh^2(\pi y)},
\]
negative values are confined to the indicated even strips and the
imaginary part is bounded below by $-t\pi/\sinh(\pi y)$.
Lemma~\ref{proper} now applies in each strip, where the residue at
its centre is $t-v_m$ when nonzero.

For \eqref{height} let $A_o,A_e$ denote the sums of
$|z-n|^{-2}$ over odd and even $n$, respectively. Taking imaginary
parts in the two partial fraction expansions gives
\[
 \frac{A_o}{A_e}
   =\frac{\cosh(\pi y)-\cos(\pi x)}{\cosh(\pi y)+\cos(\pi x)}.
\]
A negative value requires $bA_o<tA_e$, as asserted. Finally take
$v=b\ind_{2\Z+1}$. At $t=b$ the function is $b\pi\csc(\pi z)$ and
the components are the entire even strips. For $t>b$ the imaginary
part tends uniformly to $\pi(b-t)/2<0$ as $y\to\infty$. The strips
then cease to separate the components.
\end{proof}

\section{The arithmetic weights and the transition at two}\label{weights}

Let $q(n)=1$ if $|n|$ is a square at least four and $q(n)=0$
otherwise. Define
\[
 \begin{aligned}
 E_*&=\{n:|n|<6\}\cup\{n:n\text{ odd},\ |n|<11\},\\
 U_n&=S_n+q(n-1)+q(n+1)+6\ind_{E_*}(n),\\
 D_*&=\mathcal C[U_\bullet],\qquad
 \Psi_t(z)=t\frac{\pi}{2}\cot\frac{\pi z}{2}-D_*(z).
 \end{aligned}
\]
Here $U_\bullet$ denotes the sequence, as distinct from the domain
$U$ in \eqref{area}. The correction depends only on squares and a
fixed finite set. For $|n|\ge2$ the number $\beta(n)+q(n)$ is twice
the number of unordered factorizations $|n|=ab$ with $a,b>1$.
Thus every $U_n$ is an even nonnegative integer. For $n$ odd and
$|n|\ge11$ both even neighbours have a factorization using two,
and the one divisible by four also has a distinct factorization
using four. Indeed this neighbour is at least twelve in absolute
value. Hence $U_n\ge6$ on the entire odd lattice.

Theorem~\ref{strip} applies with $b=6$. For $0<t\le2$ the positive
centres of the components are exactly $\mathcal T$. For $2<t\le4$
one also obtains every positive even $m$ with $U_m=2$.
In this second class one neighbour is prime and the other is
a product of two primes, possibly equal, or a prime cube. In fact
a nonsquare with one unordered factorization has four divisors, and a
square with one has three. Examples are $m=8$ with neighbours $7,9$
and $m=28$ with neighbours $27,29$.

\begin{proposition}\label{escape}
Suppose $m$ is even and $U_m=2$. Write $g_m=\Psi_2(m)$ at the
removable point. For $0<\delta\le1/4$ the component at $m$ for
$\Psi_{2+\delta}$ lies in $|z-m|<\sqrt{\delta/6}$. The unique
inverse image $z_m(\delta)$ of $-\ii$ there satisfies
\begin{align}
 |z_m(\delta)-m|&<\delta,\label{uniform}\\
 z_m(\delta)&=m+\frac{-g_m+\ii}{1+g_m^2}\delta+O_m(\delta^2).
 \label{motion}
\end{align}
\end{proposition}

\begin{proof}
In $0<r=|z-m|\le1/2$, the two adjacent odd weights contribute at
least $12/(1+r^2)$ to $\im\Psi_{2+\delta}(z)/\im z$. The sum over
other even sites with weight $-2-\delta$ is bounded below by
$-(9/4)\,2\zeta(2)/(3/2)^2$. Therefore
\[
 \frac{\im\Psi_{2+\delta}(z)}{\im z}
       > -\frac{\delta}{r^2}+6 .
\]
The semicircle at $r=1/2$ separates the component containing points
just above $m$ from its exterior. Inside the component this inequality
implies $r^2<\delta/6$, and at the inverse image $1<\delta\,\im z/r^2$.
This proves \eqref{uniform}. For the local expansion multiply
$\Psi_{2+\delta}(z)+\ii$ by $z-m$. The product is holomorphic near
$(m,0)$ and equals
\[
 \delta+(g_m+\ii)(z-m)+O_m((1+|\delta|)|z-m|^2).
\]
The implicit function theorem gives \eqref{motion}.
\end{proof}

At $\delta=0$ the root of the product at $m$ comes from the
multiplying factor. It is absent from the original equation.
The area on the left of \eqref{area}, before multiplication by
$2/\pi$ and with $\Phi$ replaced by $\Psi_{2+\delta}$, is $\pi/2$
on each such component. Its Euclidean area is at most
$\pi\delta/12$. Thus a fixed amount of spherical area can leave
every compact subset of $\HH^+$ as the parameter decreases to two.

\section{Real inverse branches and jumps of length}\label{jumps}

We now allow an arbitrary nonnegative symmetric sequence $v$ with
$v_n\le B\sqrt{1+|n|}$ and a symmetric set $\LL\subseteq\Z$.
For real $t$ and positive integers $N$, define
\begin{equation}\label{defF}
 \begin{aligned}
 a_n(t)&=t\ind_{\LL}(n)\ind_{\{|n|>N\}}-v_n,\\
 F_{N,t}(z)&=z+\mathcal C[a(t)](z),\\
 J_N(t)&=\tfrac12\meas\{x\in\R:|F_{N,t}(x)|\le1\}.
 \end{aligned}
\end{equation}
Dependence on $v,\LL$ is suppressed. All estimates below are
uniform for $|t|\le T$ with any fixed $T>0$. The constants may
depend on $B,T$. Set $\eta(M)=\log(3M)/\sqrt M$ and
$s_+=\max(s,0)$.

\begin{theorem}\label{length}
For sufficiently large $N$ there are real analytic functions
$H_{m,N}$ on $[-T,T]$, indexed by $m>N$ in $\LL$, such that
\begin{align}
 J_N(t)&=1+\sum_{\substack{m>N\\m\in\LL}}
                   (t-v_m)_+H_{m,N}(t), \label{hinge}\\
 H_{m,N}(t)&=\frac4{m^2}\bigl(1+O(\eta(m))\bigr).
 \label{estimate}
\end{align}
At every $|a|<T$ the right and left derivatives exist, and
\begin{equation}\label{jump}
 J_N'(a+)-J_N'(a-)
   =4\sum_{\substack{m>N,\ m\in\LL\\v_m=a}}
                   \frac1{F_{N,a}(m)^2-1}.
\end{equation}
The values in the sum are taken after removing the singularities.
\end{theorem}

\subsection{All bounded real levels have only simple real preimages}

For $|u|\le1$ real we first locate the roots of $F_{N,t}(z)=u$.
We use the notation $F_{N,t}$ also for complex $t$ with $|t|\le T+2$
when discussing analytic dependence. Near an integer $m$, write
\[
 R_{m,t}(z)=F_{N,t}(z)-\frac{a_m(t)}{z-m},\qquad M=|m|.
\]
Uniformly on $|\re z-m|\le1/2$, $|\im z|\le Y_0$, for any fixed
$Y_0\ge1$, one has as $M\to\infty$
\begin{equation}\label{local}
 R_{m,t}(z)=m+O_{Y_0}(\sqrt M\log(3M)),\qquad
 R_{m,t}^{(j)}(z)=O_{Y_0}(\sqrt M)\quad(j=1,2).
\end{equation}
Indeed, for $|n|\le2M$, $n\ne m$, the distance to $n$ is at least
$|m-n|/2$. Summing the resulting harmonic series gives the first
bound for this part and the differentiated series are bounded by
convergent power sums times $O(\sqrt M)$. For $n>2M$ the paired
kernel is $2z/(z^2-n^2)=O_{Y_0}(M/n^2)$ and its first two
derivatives are $O_{Y_0}(n^{-2})$ and $O_{Y_0}(n^{-3})$.
These estimates also give, on circles of half-integer radius $r$,
\begin{equation}\label{circle}
 F_{N,t}(z)=z+O(\sqrt r\log(3r)),
\end{equation}
by using $|z-n|\ge|r-|n||$ in the inner sum.

For real $t$ and $y=\im z>0$,
\[
 \frac{\im F_{N,t}(z)}{y}
 \ge 1-T\sum_{|n|>N}|z-n|^{-2}.
\]
The sum is $O(1/y)$ for $y\ge1$, by comparison with an integral,
and $O(1/N)$ for $|\re z|\le N/2$. Hence any nonreal root has
$|\im z|\le Y_0(T)$ and $|\re z|>N/2$, by symmetry. At every
regular real point of $[-N/2,N/2]$ the same lower bound gives
$F_{N,t}'(x)>0$ by passage to the limit, omitting any removable
term.

For a root with $|\re z|>N/2$ choose the nearest integer $m$ to
$\re z$. By \eqref{local} it must have $a_m(t)\ne0$ and
$|z-m|\ll M^{-1/2}$. On $|z-m|=1/3$ the function
$(z-m)(R_{m,t}(z)-u)$ dominates $a_m(t)$ in modulus. Thus
\begin{equation}\label{implicit}
 (z-m)(R_{m,t}(z)-u)+a_m(t)=0
\end{equation}
has a unique simple root $x_m(u,t)$ inside the circle, by
Rouch\'e's theorem. This conclusion holds for all $M>N/2-1$ and
also for complex $|t|\le T+2$. The root depends holomorphically
on $t$ and is real for real $t$. When $a_m(t)=0$ it equals $m$
and is extraneous to $F_{N,t}=u$. This proves the claimed reality
and simplicity for all the original preimages.

For $a_m(t)\ne0$ differentiation gives, at $x=x_m(u,t)$,
\begin{equation}\label{sign}
 \frac1{F_{N,t}'(x)}
 =-a_m(t)\,h_m(u,t),\qquad
 h_m(u,t)=
 \frac1{(R_{m,t}(x)-u)^2-a_m(t) R_{m,t}'(x)} .
\end{equation}
The last expression extends through $a_m(t)=0$. Its denominator
is $m^2(1+O(\eta(M)))$ throughout the complex parameter disc.
In particular the negative slopes for real $t$ correspond exactly
to the integers with $a_m(t)>0$.

\subsection{Signed and unsigned lengths}

\begin{proof}[Proof of Theorem~\ref{length}]
Integrate $(F_{N,t}(z)-u)^{-1}$ on the circles in \eqref{circle}
with positive orientation. The integral divided by $2\pi\ii$
tends to one. Poles of $F_{N,t}$ contribute zeros of this
integrand. By \eqref{sign}, the absolute sum of negative residues
is at most $O_T(\sum_{m>N}m^{-2})$. The positive part therefore
also converges and
\begin{equation}\label{oriented}
 \sum_{F_{N,t}(x)=u}\frac1{F_{N,t}'(x)}=1,\qquad
 \sum_{F_{N,t}(x)=u}\frac1{|F_{N,t}'(x)|}
     =1+2\sum_{a_m(t)>0}a_m(t)h_m(u,t).
\end{equation}
Apply real change of variables on each monotone branch and
integrate the second identity over $-1\le u\le1$. Nonnegativity
justifies summing the lengths. By oddness of $F_{N,t}$ the terms
at $m,-m$ have identical integrals. This yields \eqref{hinge} with
\[
 H_{m,N}(t)=2\int_{-1}^1 h_m(u,t)\,\dd u .
\]
The bound \eqref{estimate} follows from \eqref{sign}.
The holomorphic extension and Cauchy's estimate give
$|H'_{m,N}(t)|\ll_T m^{-2}$ on the real interval. Each summand
of \eqref{hinge} thus has Lipschitz constant $O_T(m^{-2})$.
Dominated convergence permits both one-sided differentiations,
even when the $v_m$ accumulate. Only $v_m=a$ contributes to
their difference. At such a site \eqref{implicit} gives $x_m=m$,
so the jump is
\[
 H_{m,N}(a)=2\int_{-1}^1\frac{\dd u}{(F_{N,a}(m)-u)^2}
             =\frac4{F_{N,a}(m)^2-1}.
\]
This proves \eqref{jump}.
\end{proof}

The same argument for the unsigned length works with any fixed
bounded real interval after changing the threshold for $N$.
When some $v_m<t$ on the active tail, every nondegenerate
subinterval of $[-1,1]$ acquires strictly positive excess length.
The signed identity in \eqref{oriented} remains unchanged.

\section{A linear integral on a fixed set}\label{fixedset}

\begin{proof}[Proof of Theorem~\ref{linearintro}]
Use $v=S$ and $\LL=6\Z$ in Theorem~\ref{length}.
At $t=0$ all real inverse branches have positive derivative,
$F_{N,0}=F$ and $\meas E=2$. For $t\le0$ we have $J_N(t)=1$.
Formula \eqref{jump} gives the asserted sum for the right
derivative. We next recover the same quantity without taking
a parameter limit.

For any real $|u|\le1$ consider
\[
 \frac{C_N(z)}{(F(z)-u)^2}.
\]
On the half-integer circles the numerator is $O(\log(3r))$,
by the same pairing as in \eqref{circle} with bounded weights.
The integral tends to zero. A pole of $C_N$ at a pole of $D$
is cancelled. At any other pole $m$ of $C_N$,
$S_m=0$ and $|F(m)|>1$ by \eqref{local}. The residue is
$(F(m)-u)^{-2}$. At a root $x$ of $F(x)=u$ it is
\begin{equation}\label{linearres}
 \frac1{F'(x)}\left(\frac{C_N}{F'}\right)'(x)
\end{equation}
by expansion to second order in $z-x$.

We justify the passage to the whole real axis. For $x\in E$ far
from zero let $n$ be the nearest integer, $M=|n|$ and
$\rho=|x-n|$. By \eqref{local} we have $S_n\ge1$ and
$\rho\asymp S_n/M$. Separating the nearest term gives
\[
 \begin{aligned}
 F'(x)&\ge S_n/\rho^2,&
 |F''(x)|&\ll S_n/\rho^3+\sqrt M,\\
 |C_N(x)|&\ll \rho^{-1}+\log(3M),&
 |C_N'(x)|&\ll \rho^{-2}+1 .
 \end{aligned}
\]
Since $\rho\ll M^{-1/2}$, these imply
$|(C_N/F')'(x)|\ll1$ on the distant part of $E$. On the compact
remainder $C_N$ is regular for all sufficiently large $N$ and
$F'\ge1$ at regular points. This proves absolute integrability
on $E$. The absolute sum of \eqref{linearres} is uniformly bounded
in $u$ by \eqref{oriented} at $t=0$. The other residues are
$O(m^{-2})$. We may therefore integrate the residue identity from
$-1$ to $1$ and use $\dd u=F'(x)\dd x$ on each inverse branch.
At $m$ and $-m$ the two contributions sum to $4/(F(m)^2-1)$.
This proves \eqref{fixed}.
\end{proof}

Denote the integral in \eqref{fixed}, including the minus sign,
by $I_N$. Two consequences distinguish a counting asymptotic from
a test for existence.

\begin{corollary}\label{equivalence}
The set $\mathcal T$ is infinite if and only if $I_N>0$ for every
sufficiently large $N$. For each constant $A>0$ one has
\[
 \#(\mathcal T\cap[1,X])\sim A\frac{X}{\log^2 X}
 \quad\Longleftrightarrow\quad
 I_N\sim \frac{4A}{N\log^2 N}.
\]
\end{corollary}
\begin{proof}
The first assertion follows from positivity in \eqref{fixed}.
Let $P(X)$ be the count and $R(X)=\sum_{m\in\mathcal T,\ m>X}m^{-2}$.
Equations \eqref{local} and \eqref{fixed} give
$I_N=4R(N)(1+O(\eta(N)))$. The identities
\[
 R(X)=-X^{-2}P(X)+2\int_X^\infty P(s)s^{-3}\,\dd s,\qquad
 P(X)=-X^2R(X)+2\int_0^X sR(s)\,\dd s
\]
follow by summing over individual centres. Substitute the stated
asymptotic in the first for the forward implication and that of
$R(X)$ in the second for the converse. Here
$\int_X^\infty s^{-2}\log^{-2}s\,\dd s\sim 1/(X\log^2 X)$
and $\int_2^X\log^{-2}s\,\dd s\sim X/\log^2 X$.
\end{proof}

\section{Two jumps and almost-prime neighbours}\label{chen}

Take $v_n=U_n$ and $\LL=2\Z$ in \eqref{defF}. Write
$\Delta_N(a)=J_N'(a+)-J_N'(a-)$ for this choice. From
Theorem~\ref{length}, for $0<t\le2$ and all sufficiently large $N$,
\[
 J_N(t)>1\quad\Longleftrightarrow\quad
             \mathcal T\cap(N,\infty)\ne\varnothing.
\]
The jump $\Delta_N(0)$ uses $D_*$ at its removable points.
The uncorrected integral $I_N$ uses $D$ there. The two tests
have precisely the same set of contributing centres, and their
individual weights agree up to a relative error $O(\eta(N))$.

\begin{corollary}\label{lower}
For all sufficiently large $X$, every $2<t\le4$ and every
$w\in\HH^-$, the equation $\Psi_t(z)=w$ has
$\gg X^{0.971}/\log^2 X$ distinct solutions in $\HH^+$ whose real
parts lie between $X+1/2$ and $X+X^{0.971}+3/2$. Moreover,
\begin{equation}\label{combined}
 \Delta_N(0)+\Delta_N(2)\gg\frac1{N\log^2 N}.
\end{equation}
\end{corollary}
\begin{proof}
By Wu \cite[Theorem~5]{wu}, at least a constant times
$X^{0.971}/\log^2 X$ primes $p\in[X,X+X^{0.971}]$ have
$\Omega(p+2)\le2$, with multiplicity counted in $\Omega$.
Each $m=p+1$ is even with $U_m\le2$. Apply Theorem~\ref{strip}
to the distinct strips at these centres. For the second assertion
use starting points $X=N+2j(2N)^{0.971}$ with $j\ge0$ and
$X+(2N)^{0.971}\le2N-1$. The intervals are disjoint and number
$\gg N^{1-0.971}$. Each resulting centre contributes
$\gg N^{-2}$ to one of the two jumps by \eqref{estimate} and
\eqref{jump}.
\end{proof}

The converse to the implication from Wu's condition to $U_m\le2$
fails, as $m=28$ shows. Even if $\mathcal T$ were finite,
\eqref{combined} could hold with the entire contribution in
$\Delta_N(2)$. In the complex plane Proposition~\ref{escape}
describes the corresponding loss of inverse images at two.
In the real problem the absolute values in \eqref{oriented}
permit a jump at that same parameter. A lower bound for
$\Delta_N(0)$ alone remains open.

\newpage
\section*{Computational supplement}
The script \texttt{anc/check.py} verifies the twin-prime criterion by
primality testing and the corrected weights by counting unordered
factor pairs. Among even $m$ with $6\le m\le20000$, it finds $341$
centres with $U_m=0$ and $1541$ with $U_m=2$. It also bounds
imaginary parts at selected points by rational arithmetic.
The output is in \texttt{anc/check.txt}.

For Figure~\ref{fig:centres}, \texttt{anc/branches.py} samples $73$
directions about each active centre. For $z=m+r\e^{\ii\theta}$ it
uses bisection in $0<r<1/2$ on
\[
 r^2\sum_{n\in\Z}\frac{U_n-t\ind_{2\Z}(n)}{|z-n|^2}.
\]
This is $r^2\im\Psi_t(z)/\im z$ away from the real axis, with the
limiting expression at the endpoints. The script sums up to
$|n|=65536$ with a tail correction. Doubling the cutoff from $32768$
changed the sampled radii by less than $10^{-6}$. Coordinates are in
\texttt{anc/branches.txt}. Both scripts use the Python standard
library. The proofs are independent of these computations.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on conformal components and real preimage lengths for divisor kernels at twin-prime centres as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, finite checks and preparation of the English manuscript. This included the comparison of centres 6 and 8 and the numerical contours in Figure 1. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}